\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.10in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathsf H}
\newcommand{\II}{\mathsf I}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\eps}{\varepsilon}

\title{The boundary of a sum of two planar paths\\[2pt]
\large and the number of ways to join two polygon assemblies}
\author{Joshua Nunley}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How many unit squares can meet the boundary of a sum of two planar
paths, counting all holes? For length budgets $a\ge b$ we prove
that the maximum is $ab\exp(-\Theta(\sqrt{\log b}))$ as $b$ grows.
The same estimate counts the largest number of ways to join
two polyominoes of $a$ and $b$ cells. The lower bound at equal
budgets comes from the interlocking brushes of Asinowski and
coauthors. For the upper bound we associate two path parameters
to a random boundary square. If there are many squares, these
parameters share little information. We use this to align thin
rectangles at many scales by revealing a short sequence of bits
only once. We give a deterministic listing algorithm.
The same square-root saving in the exponent holds for listing
when the smaller piece comes with a description of
$(\log(2b))^{O(1)}$ steps starting from one cell. Each step
forms a connected union of two translated earlier pieces.
We also classify whole-edge
joins of regular polygon assemblies. At exact sizes
the same estimate holds for every fixed regular polygon if the
pieces must meet in precisely one closed side. Allowing incidental
partial seams restores quadratic growth except for triangles,
squares and hexagons.
\end{abstract}
\section{A boundary estimate}
A translation that brings one piece into contact with another is close to
a collision and also to an allowed position. This observation leads to
a useful form of the boundary problem. Write $X-Y=\{x-y:x\in X,y\in Y\}$.
A path here means a continuous map from a compact interval into the
plane. We use the same letter for its image. Paths can stop, retrace,
cross themselves and make arbitrarily many turns. All logarithms are
binary unless indicated otherwise.

\begin{theorem}\label{thm:main}
Suppose $X,Y$ are rectifiable planar paths with length budgets $P,Q$,
and $0<h\le\min(P,Q)$. Put $m=\min(P,Q)/h$. For fixed $A\ge 1$,
let $F$ be an $h$-separated set, each of whose points lies within
$Ah$ of a point of $X-Y$ and within $Ah$ of a point of its complement.
Then
\[
 |F|\le C\frac{PQ}{h^2}\exp(-c\sqrt{\log m}),
\]
with positive constants depending only on $A$.
This includes the centers of the closed grid squares of side $h$
meeting $\partial(X-Y)$, with $A=2$.
\end{theorem}

Replacing $Y$ by $-Y$ gives the sum version. The bound controls the
whole boundary at the observation scale even when the paths enclose
very thin cavities. For polyominoes, Observation~12 of
Asinowski et al.~\cite{brush} identifies the placements with missing
neighbors of a difference set. Their Theorem~4 gives almost quadratically
many such neighbors, leaving open whether a fixed fraction of the
product can be attained. Section~\ref{sec:applications} gives the
consequences of the upper bound and shows that replacing the square
root by a larger power is impossible.

\paragraph{Why directions matter.}
At a typical scale $r$, two pieces of the paths lying in disks of radius
$r$ have one of two behaviors. Either all the chord pairs have small
determinant and there is little room for separated outputs, or the
difference contains a substantial area of deep interior. In the latter
case the points we count have to avoid many small squares. The
difficulty is that a pair may fill a constant fraction only of a
\emph{thin rectangle}, and the rectangles need not point the same way.
We make their directions agree often enough by conditioning on a single
random variable. Its entropy is paid for by the loss already present in
the product bound. This makes the cost independent of the number of
scales. We prove the information and area statements first.

\subsection{Revealing a direction}
A line direction is a point of the circle of circumference $\pi$,
with distance measured by the shorter arc. We use Shannon entropy
$\HH$ and mutual information $\II$ in bits, and the entropy chain rule
as in \cite[Ch.~2]{ct}. Write $h_2$ for binary entropy.

\begin{lemma}\label{lem:align}
Let $U,V$ be arbitrary jointly distributed finite random variables.
For each of finitely many indices $i$, let $a_i(U),b_i(V)$ be line
directions. There exists a deterministic function $L=L(U)$ with
\[
 \HH(L)\le \frac{\II(U;V)}{h_2(1/3)-h_2(1/16)}
\]
such that for every value $\ell$ of positive mass and every $i$ there
is a direction $\gamma_{\ell i}$ satisfying
\[
 \Pr\bigl(\dist(a_i,\gamma_{\ell i})\le\dist(a_i,b_i)
             \mid L=\ell\bigr)\ge 1/32 .
\]
\end{lemma}
\begin{proof}
At a node of a binary tree use the law conditional on reaching that
node. Stop when the conclusion about directions holds for all indices.
Otherwise choose a failing index $i$. Each atom of $a_i$ has mass
less than $1/32$, by trying the atom itself as reference. Sweep a
half-open interval $J$ of the circle until its mass lies in
$[1/3,2/3]$, possible by the atom bound. Ask whether $a_i$ belongs to
$J$. Predict the answer by membership of $b_i$ in $J$. A disagreement
forces a shortest arc between the two to meet one endpoint of $J$.
Trying each endpoint as reference bounds the error by $1/16$.
Thus the queried bit has entropy at least $h_2(1/3)$ and, given $V$,
entropy at most $h_2(1/16)$, since one only needs the error bit.

Make all choices deterministic. Each nontrivial split reduces the
number of possible $U$ values on both children, so this tree is finite.
Let $L$ be the leaf. Pad the answer sequences by zero after a stop
up to the maximum depth. The padded sequence and the leaf determine
one another. By the chain rule the entropy is at most the expected
depth, while the mutual information with $V$ is at least the expected
depth times the positive entropy difference above. Finally
$\II(L;V)\le\II(U;V)$ since $L$ is determined by $U$.
\end{proof}

\subsection{Area away from the complement}
\begin{lemma}\label{lem:depth}
Let two subpaths, each of length at most $Tr$ for $T\ge1$, lie
in respective disks of radius $r$. Let their endpoint displacements
be $a,b$ and $H=|\det(a,b)|>0$. Their difference contains a set of
area at least $H/2$ whose points have distance at least
$c_0H/(Tr)$ from its complement, for an absolute $c_0>0$.
\end{lemma}
\begin{proof}
Parametrize the two paths on $[0,1]$. Let $f$ be their difference
on the unit parameter square, and let $\Gamma$ be the oriented image
of its boundary. Opposite sides agree with opposite traversals
after translation by $a$ or $-b$. Let $\Lambda$ be the lattice they
generate. A fundamental parallelogram has area $H$.

We use the elementary winding number about a point off a loop.
Measure the change of argument in turns, subdividing the parameter
interval into pieces on which a continuous argument exists.
The changes add and reverse sign under reversal. Their sum on a loop
is integral, and is locally constant under perturbations missing the
point, by continuity on a common subdivision. This also gives
invariance under a homotopy missing the point. In particular a
contractible loop in the punctured plane has winding number zero.
A convex parallelogram winds once about an interior point, with
sign given by orientation, since each ray meets its boundary once.

We apply this count even if the paths retrace themselves.
Take $z$ outside $\Gamma+\Lambda$. Draw translates of the loop
$\Gamma$ by $ia-jb$ for $-k\le i,j\le k$. The sum of their winding
numbers about $z$ equals the winding number of the outer circuit,
since interior sides cancel in opposite pairs. Straighten each side of
that circuit to its chord by linear interpolation. Each moves by at
most $2r$. The straight circuit is the boundary of the translate by
$f(0,0)$ of the image of $[-k,k+1]^2$ under $(u,v)\mapsto ua-vb$.
As $k$ increases its sides go to infinity and its interior eventually
contains $z$, since this linear map is invertible. Thus for large $k$
the homotopy misses $z$ and the sum is $1$ or $-1$. At least one
translated loop winds nontrivially. If $\dist(z,\Gamma+\Lambda)\ge d>0$,
the same is true of that loop about every point in the open ball
of radius $d$ around $z$. Each such point lies in the corresponding
translated image of the parameter square, since otherwise the loop
could contract there in the punctured plane.

The four sides of $\Gamma$ have total length at most $4Tr$.
Arclength cuts at distance $d$ cover their $d$-neighborhood by
$O(1+Tr/d)$ disks of radius $2d$. Its projection modulo $\Lambda$
has area at most $C(Trd+d^2)$, by partition into translates of a
half-open fundamental cell. This needs no lower bound on the shortest
lattice vector. Set $d=c_0H/(Tr)$. Since $H\le4r^2$, choosing $c_0$
small leaves at least $H/2$ of the cell outside that neighborhood.
By the winding argument each such residue has a representative
at depth at least $d$ in the original image. The area of the deep
set is at least its projected area.
\end{proof}

\section{Entropy lost at successive scales}
Rescale to $h=1$. We may assume $D=|F|>0$. Any disk of radius
$R\ge1$ contains $O(R^2)$ points of $F$, by separation. Unit arclength
cuts therefore give $D=O_A(PQ)$, sufficient for bounded $m$.
In the sequel implicit constants may depend on $A$.

Choose $Z$ uniformly in $F$. At each $z\in F$ choose one pair of
witness parameters, using arclength parametrizations. Round each
parameter down to an integer and call the results $U,V$. For the
corresponding point $w=X(U)-Y(V)$ we have $|w-z|\le A+2$.
Retain the same choices at every scale. Given $U,V$ there are
only $O(1)$ possible $Z$ values, while there are at most $2P,2Q$
individual parameter values. Consequently
\begin{equation}\label{eq:cost}
 \II(U;V)=\HH(U)+\HH(V)-\HH(U,V)\le\log(CPQ/D).
\end{equation}

Fix a sufficiently large integer $s$ and write
\[
 \delta=2^{-s},\qquad K=2^{4s},\qquad T=\delta^{-1},
 \qquad j=\lfloor\log_K m\rfloor .
\]
Use $r=K^i$ for $1\le i<j$, assuming $j\ge2$. At each such scale
cut a path whenever its distance from the last cut first reaches $r$.
A complete piece stays in a radius-$r$ disk and has chord length $r$.
There is at most one incomplete tail, also in such a disk.
Use a fixed convention at shared endpoints. The pieces containing
$U,V$ have full chord directions $a_i(U),b_i(V)$, with an arbitrary
fixed value on a tail. These are separate functions of the two
parameters, as required by Lemma~\ref{lem:align}. The cuts need not
be nested.

\paragraph{Small determinants.}
For a pair of pieces let $H$ be the maximum absolute determinant of a
chord of the first with a chord of the second. Compactness ensures a
maximum. Call $z$ marked at this scale if both pieces are complete,
each has length at most $Tr$ and $H\ge\delta r^2$. We claim that
\begin{equation}\label{eq:bad}
 \#\{\text{unmarked points}\}\le C_1\delta PQ.
\end{equation}
There are at most $1+P/r$ and $1+Q/r$ pieces. The number of pieces
longer than $Tr$ on the first path is at most $P/(Tr)$, and likewise
on the second path. Each pair accounts for $O(r^2)$ points. Tails
and long pieces therefore cost $O((P+Q)r+PQ/T)=O(\delta PQ)$,
since $K\le r\le m/K$.

On complete pieces every second chord has normal projection at most
$H/r$ in absolute value relative to the first full chord direction
$a_i$, and the analogous bound holds with the roles reversed. The
sine of the angle between the two full chords is at most $H/r^2$.
Resolving a first chord into components along and perpendicular to
$b_i$ shows that its projection on the normal to $a_i$ is at most
$H/r+2rH/r^2=3H/r$. The difference therefore has width at most
$4H/r$ normal to $a_i$ and diameter at most $4r$. When
$H<\delta r^2$, packing in this rectangle enlarged by $A+3$ gives
$O(r(\delta r+1))$ points. Summing this over pairs proves
\eqref{eq:bad}.

\paragraph{Rectangles with one direction.}
Apply Lemma~\ref{lem:align} to the entire list of scales.
Suppose
\begin{equation}\label{eq:large}
                   D>C_2\delta PQ,\qquad C_2\ge64C_1 .
\end{equation}
At a fixed scale the direction event of that lemma has unconditional
probability at least $1/32$. By \eqref{eq:bad}, at least $1/64$ of
the total probability is both marked and in that event. We call
these points selected. No bound on unmarked probability conditional
on an individual leaf is needed.

For a selected point let $\gamma=\gamma_{Li}$. Since line distances
are at most $\pi/2$, we have
$|\sin(a_i-\gamma)|\le|\sin(a_i-b_i)|\le H/r^2$.
Rotating the width estimate above to $\gamma$ costs at most $4H/r$.
The difference of the pieces lies in the rectangle centered at $w$,
of length $128r$ along $\gamma$ and width $24H/r$.
By Lemma~\ref{lem:depth} on the maximizing subpaths, at least $H/2$
of its area is occupied by points at distance at least
$c_0\delta^2r$ from the complement of $X-Y$.
The rectangle has area $3072H$. Its width is at most $96r$ and at
least $24\delta r$. For sufficiently large $s$ it lies in the disk
of radius $100r$ about $z$ and contains the disk of radius $2000r/K$
about $z$. Moreover
\[
                 c_0\delta^2r>A+2000r/K ,
\]
since $1/r\le 1/K=\delta^4$.

\paragraph{From area to missing children.}
Use four nested grids with side lengths $1024K^i$, $0\le i<j$.
In each coordinate use the same origin throughout, either zero or
$1024K^j/3$. The relative shift at each level is a third or two
thirds of a cell since $3\nmid K$. In one coordinate a point has
margin at least a sixth of the side for one of the origins. Choose
the two coordinates separately. Thus each selected point can be
assigned to one grid with its rectangle entirely in its parent cell
$S$ of side $1024r$. Use half-open cells and break ties deterministically.
A child has diameter less than $2000r/K$. The child of the point
lies inside the rectangle. Every child meeting the deep set just
found contains no point of $F$, since otherwise its exterior witness
would lie within distance $A+2000r/K$ of a deep point.

Fix one grid, a leaf and a parent. Of the $K^2$ children let $u$ be
the fraction containing any selected point of this leaf assigned to
this grid, and $v$ the fraction empty of \emph{all} of $F$. Then
\begin{equation}\label{eq:uv}
                           u\le C_3 v.
\end{equation}
Indeed, all relevant rectangles have the same direction and length.
Keep disjoint ones greedily in decreasing width. Any rejected
rectangle lies in the concentric triple of one kept rectangle, by
intersection and the ordering of widths. Their total union has area
at most nine times the sum of the kept areas. Each kept rectangle
has at least a fraction $1/6144$ of its area in the empty children.
The union covers all the children counted by $u$, proving
\eqref{eq:uv} with $C_3=9\cdot6144$.

\paragraph{A constant loss.}
At this scale one grid receives probability at least $1/256$.
For that grid, condition on the leaf and parent. The conditional
probability of assignment is at least $p=1/512$ on a set of
leaf-parent pairs of probability at least $p$, by averaging.
For each such pair, if $u\ge p/2$, at least a fraction
$p/(2C_3)$ of children are empty by \eqref{eq:uv}, so the entropy
of the child falls short of $2\log K$ by a positive constant.
If $u<p/2$, a set of children of uniform mass $u$ has conditional
mass at least $p$. The entropy deficit is the relative entropy
from uniform. Grouping this set and its complement by the log-sum
inequality lower bounds it by the binary relative entropy of masses
$q\ge p$ and $u<p/2$, uniformly positive. Indeed this quantity
increases in $q$ and decreases in $u$ for $q>u$. The other grids
have nonnegative deficits. The four expected deficits conditional
on leaf and parent therefore sum to at least an absolute constant
at each step.

\paragraph{Summation.}
On any grid the coarsest cell has entropy at most
$\log(CPQ/r_*^2)$, $r_*=K^{j-1}$, by arclength cuts of size $r_*$
and the bounded witness distances. Each bottom cell contains at
most a constant number of representatives. The finer cell determines
its parent. Apply the chain rule along each grid conditional on $L$
and sum, allowing a different favorable grid at each step. For an
absolute $\eta>0$ this yields
\[
 4(\log D-\HH(L))\le 4\HH(Z\mid L)
 \le 4\log(CPQ/r_*^2)+8(j-1)\log K-\eta(j-1)+O(1).
\]
The scale terms cancel. Lemma~\ref{lem:align} and \eqref{eq:cost}
give $\eta(j-1)\le C'\log(C''PQ/D)$. Under \eqref{eq:large}
the right side is $O(s+1)$, whereas $j-1\ge(\log m)/(4s)-2$.
Set $s=\lfloor c_1\sqrt{\log m}\rfloor$ with $c_1>0$ sufficiently
small. For all large $m$ this gives a contradiction, proving
Theorem~\ref{thm:main}.\qed

\section{Joining and listing polyominoes}\label{sec:applications}
Identify a polyomino with a finite, nonempty, four-connected set
of centers in $\Z^2$, each bearing a closed unit square. For two
fixed orientations a composition is an integer translation of the
second piece for which the interiors do not overlap and some two
squares share an edge. Count each translation once. We test the
final position, so insertion into a hole is allowed.

\begin{corollary}\label{cor:poly}
For pieces of at most $n$ cells each, the maximum number of compositions
is $n^2\exp(-\Theta(\sqrt{\log n}))$. The maximum number of unit grid
squares meeting the boundary of a difference of paths of lengths at
most $n$ has the same form.
\end{corollary}
\begin{proof}
For center sets $A,B$, the forbidden translations are $F=A-B$ and the
answers are precisely the lattice points outside $F$ with a neighbor
in $F$ \cite[Observation~12]{brush}. Traverse a spanning tree of
each piece in both directions along unit grid edges, giving paths
$X,Y$ of lengths at most $2n$. A singleton gives a constant path.
Then
\[
                        (X-Y)\cap\Z^2=F.
\]
Indeed, if the paths meet after integer translation, the two meeting
unit grid edges share an endpoint, and the same conclusion holds
with a point in place of an edge. Thus each answer is outside the
continuous difference and within one unit of it.
Apply Theorem~\ref{thm:main} with $P=Q=2n$, $h=1$.

For every $n$, two pieces of at most $n$ cells each have at least
$n^2/2^{8\sqrt{\log n}}$ compositions \cite[Theorem~4, (1)]{brush}.
Each such lattice point is within one unit of the boundary by the
segment to its forbidden neighbor. Each closed unit square can account
for only boundedly many of the points. For the length budget $n$ use
the construction at $\lfloor n/2\rfloor$ and the same spanning walks.
\end{proof}

The square root in the exponent is thus sharp. The constant in the
exponent and typical behavior over pairs of a given size remain open.
The maximum is superlinear by a wide margin even though its ratio to
$n^2$ tends to zero.

\subsection{What changes when one input is longer?}

There is a comparison that preserves even the unknown factor in
the equal-size maximum. Let $J(a,b)$ denote the maximum number of
compositions at cell budgets $a,b$, and $D(a,b)$ the maximum
number of closed unit squares of the standard grid meeting the
boundary of a difference of paths of length at most $a,b$.
Use integer budgets for $J$ and real ones for $D$.

\begin{theorem}\label{thm:ratios}
For $a\ge b\ge1$ and $T=J$ or $D$,
\[
             T(a,b)\asymp (a/b)\,T(b,b).
\]
The comparison constants are absolute. In particular the loss
from $ab$ has order $\exp(-\Theta(\sqrt{\log b}))$ as $b$ tends
to infinity, uniformly in $a$. At mesh $0<h\le b$, replace both length
budgets by their ratios to $h$.
\end{theorem}
\begin{proof}
Partition a spanning walk of the first piece into groups of at most
$b$ successive vertices. Every possible composition survives in a
group containing a witnessing cell. For paths, split the longer
parameter interval by arclength into pieces of length at most $b$.
The boundary of a finite union of closed sets lies in the union of
their boundaries. These two arguments give the upper bounds.

For the converse take an extremal pair $X,Y$ at budgets $b,b$.
Use centers in the discrete problem. Exchange the pieces if necessary
so the horizontal span of $X$ is at least that of $Y$. Exchange negates
the translations and preserves the grid. In the continuous problem
choose one boundary point $z$ in each counted square. In the discrete
problem take each composition $z$. Unless the horizontal projection
intervals of $X$ and $z+Y$ coincide, one extreme column of $X$ lies
strictly outside the projection of $z+Y$. Coincidence fixes the
horizontal displacement. The possible vertical displacements lie in
an interval of length at most $2b+2$, by contact or adjacency.
Hence the exceptional case costs only $O(b)$ sites or squares,
including squares meeting the same grid line.

If these exceptions account for at least half the count, a long bar
against a single square, or a segment against a point, suffices.
Otherwise, reflecting both sets in the vertical axis through the
origin if necessary, keep at least a quarter
of the count for which $z+Y$ lies strictly to the right of the
leftmost column of $X$.

For $a<20b$ take the original pair. Otherwise place
$\lfloor a/(10b)\rfloor$ copies of $X$ one above the next at
vertical spacing $\lceil6b\rceil$. For polyominoes join their
leftmost sites at corresponding heights by filling the intervening
column at that same horizontal coordinate. For paths start each
copy at a leftmost point, walk to one end and back, then to the
other end and back, and continue vertically to the next copy.
In either construction a copy and one connecting interval cost
at most $10b$ cells or length. The retained guests at a copy
miss this connector. They miss all other copies as well, since
their vertical projections lie within $b+1$ of that copy's
projection. The translated lists are disjoint, including the
unit squares in the continuous problem, by the spacing and the
bound on the vertical displacement range.

For paths we must also keep an exterior witness arbitrarily close.
At the chosen boundary point the translated compact guest meets
the selected copy and misses the connector and all other copies
by positive distance. Thus in a neighborhood the enlarged
difference agrees with the selected translate of $X-Y$.
The point is still on its boundary. Integral spacing preserves
the grid, proving the desired lower bound.
\end{proof}

\subsection{A sparse enumeration algorithm}
A direct bitmap algorithm marks all center differences and scans for
neighbors in quadratic time \cite[Theorem~13(i)]{brush}. Even scanning
a packed bitmap of the entire possible range can take order
$n^2/\log n$ word operations. We can avoid that scan.

\begin{theorem}\label{thm:algorithm}
Let the inputs have $n$ and $m$ cells, $n\ge m$. On a word RAM with
constant-time shifts, Boolean operations and indexed access, and
$\Theta(\log n)$-bit words of at least $2\lceil\log(n+2)\rceil$
bits plus a fixed address margin,
deterministic listing takes
\[
       O\left(\frac{nm}{\log m}
              \exp\bigl(-c'\sqrt{\log\log m}\bigr)\right)
\]
time and words of space as $m$ grows, for some $c'>0$, including
precomputation. For bounded $m$ the cost is $O(n)$.
The input consists of cell lists with coordinates and offsets in a
bounded number of words, or already normalized.
\end{theorem}
\begin{proof}
Translate each input by a fixed center so that all
coordinates are $O(n)$ by connectivity. Retain the offset for output.
Sort the lists and their four unit shifts by stable counting sorts
and merge them to recover the neighbors. This and the spanning
walks take $O(n)$ time. For bounded $m$ one can likewise sort and
merge the $O(nm)$ differences and their shifts directly.

Cut each walk into consecutive chunks of $k=\lfloor(\log m)/8\rfloor$
steps, sharing endpoints. Pad the last chunk with stationary steps,
also for a singleton. Take $b$ the largest power of two with
$16b^2\le\log m$. Small inputs can use direct enumeration. Use blocks
whose integer sites have the same pair of quotients on division by
$b$ with residues in $[0,b)$. For negative coordinates use floor
division, implemented by a bias divisible by $b$ and a shift.
One block fits in one word. Every
pair of chunks gives a local difference set and the union of these
sets is $F$.

A chunk has a three-bit code per step. For each ordered pair of codes
and each pair of residues of their start difference, tabulate the
local set in block coordinates, omitting the quotient of the start
difference. The following records suffice.
\begin{enumerate}
\item In each row, record the two ends of every maximal run of
consecutive full blocks.
\item For each block that is neither empty nor full, record its key
and its $b^2$ membership bits.
\item Issue one query per distinct block containing an outside
lattice neighbor of this local set, coalescing duplicates within
the table entry. Request membership masks on
it and on the four blocks sharing its sides.
\end{enumerate}
A directory with pointers to variable-length lists costs
$O(2^{6k}b^2\operatorname{poly}(k))=o(m)$ time and words to construct
by brute force. Invalid codes can have empty entries.

For a given pair and residue there are at most
\[
             O\left((k/b)^2\exp(-c\sqrt{\log(k/b)})\right)
\]
records. Indeed, each mixed block has an included and an excluded
site. The segment between them meets the boundary of the continuous
difference, by the lattice identity in the proof of
Corollary~\ref{cor:poly}. The same argument uses adjacent blocks for
run ends, and adjacent sites for outside neighbors. A boundary square
at mesh $b$ can account for only boundedly many such records, since
the relevant blocks are within a bounded number of block steps.
Apply Theorem~\ref{thm:main} with budgets $k,k$, even for short
chunks. This gives the claimed record bound.

Append the lists for the $O(nm/k^2)$ actual pairs, shifting block
keys by the omitted quotient. The number of records is
\[
       O\left(\frac{nm}{b^2}\exp(-c\sqrt{\log(k/b)})\right).
\]
All row and column keys have range $O(n)$ after a fixed bias.
Include all requests, even where no membership record occurs.
Group by key with stable counting sorts on the separate fields.
A full run contributes a positive event at its start and a negative
event just past its end. Sweep each represented row, maintaining
a coverage count. At a key process all signed events before answering
requests. Return a full mask if covered and otherwise the bitwise
union of local mixed masks there, using zero for an absent key.
Sort the answers by requesting block and direction, coalescing
duplicates. No gaps need to be scanned.

Every global outside neighbor is a local outside neighbor of at
least one contributing pair. Thus its block is queried. The five
masks at each distinct query determine all its answers. Tabulate
the list of offsets for every five-mask input in
$O(2^{5b^2}\operatorname{poly}(b))=o(m)$ time and space. Output costs
one operation per answer up to constants, within the bound by
Theorem~\ref{thm:ratios}. Since $b^2=\Theta(\log m)$ and
$\log(k/b)=\Theta(\log\log m)$, the claimed resources suffice.
\end{proof}

The algorithm still visits all pairs of chunks. It need not be fast
on a particular pair of shapes with a small answer set.

\subsection{Reusing translated pieces}\label{sec:reuse}

Repeated patterns give a different algorithm. For instance, if
one input is given as a single bar, a row of the forbidden set
may contain nearly the entire available range. It is enough to
know the ends of its runs. More generally we can charge the
algorithm to the actual answer counts for smaller pieces.

Represent the $m$-cell input $B$ by a list starting with a single
cell. Each later entry is the union of two translated earlier
entries, possibly two copies of the same entry. An entry can be
used repeatedly. Require the list to have $O(m)$ entries, with
each entry used in making the last one, and coordinates normalized
as before. Write $B_i$ for the entries. Each occurrence as an
operand of a union counts once. Write $u_i$ for the number of uses of $B_i$. Let $k_i$ be
the number of outside lattice neighbors of $A-B_i$, where $A$ is
the other input. This definition makes sense even for disconnected
intermediate sets.

Translated productions occur in the polyomino grammars of
Winslow \cite[p.~5]{pcfg}. Here we drop the labels and allow
overlap. We ask for connected entries only where we apply a
boundary estimate to them.

\paragraph{Listing bound.}
Given such a description, one can count and report all compositions
deterministically in time and words of space
\[
          O\left(n+m+k_{\rm last}+\sum_i u_i k_i\right).
\]
In particular, if the description has at most a fixed power of
$\log(2m)$ entries, all connected, the cost is
\[
                      O(nm\exp(-c''\sqrt{\log m})).
\]
The condition concerns just one piece. The other can be arbitrary.

\begin{proof}
Each entry occurs translated inside the final piece. Anchoring it
at any of its cells therefore keeps its coordinates and the
relative shifts in $O(m)$, even for disconnected entries.
Use $3\lceil\log(n+2)\rceil+O(1)$ bits per word here. Indeed
$k_i\le 4n|B_i|\le 4nm$ and there are $O(m)$ uses.

Store each forbidden set by the maximal consecutive integer runs
in its rows, ordered by row and then by start. Each run has a
distinct outside neighbor immediately to its left. The first list
is obtained by counting sorts. A translation of the second input
just shifts its list in the opposite direction, preserving order.
A union of two entries calls for a union of two such shifted
lists. Merge in linear time, coalescing consecutive or overlapping
intervals of one row. The cost is bounded by the two operands'
numbers of runs, even if the result has far fewer. At the root
take the union of the four unit shifts of the list and subtract
the original list, again by merging sorted intervals. This gives
precisely the answers, with disjoint intervals. The length sum
counts them. Expanding the intervals lists them.

For the second assertion each operand has at most $m$ sites,
so Theorem~\ref{thm:ratios} bounds each $k_i$ by
$O(nm\exp(-c\sqrt{\log m}))$. The number of uses is twice
the number of unions. Absorb the polylogarithmic factor by
decreasing the constant in the exponent.
\end{proof}

The same time bound can hold even with polynomially many distinct
building blocks. Suppose the smaller piece is supplied as a union
of $O(m/t)$ translates of connected templates of size at most $t$,
where $m^\eps\le t\le m$ for fixed $\eps>0$ and the total size
of the \emph{distinct} supplied templates is at most $m^{1-\eps}$.
Generate their difference sets against $A$ directly, sorting
by template, row and column with counting sorts. Coalesce into
run lists. This costs $O(nm^{1-\eps})$ time and space. The list
for each occurrence has at most
$O(nt\exp(-c\sqrt{\log t}))$ runs by
Theorem~\ref{thm:ratios}. Translate all occurrence lists, sort
their intervals together by row and start, coalesce and finish
as before. This again costs $O(nm\exp(-c''\sqrt{\log m}))$
overall, with a possibly smaller constant $c''$.

The short union description above includes instances with nearly the maximum number of
answers. In Section~\ref{sec:brushes} take the square version of
the smaller piece at size $m=b$. Its description has
$O(\log^2(2m))$ entries. Indeed for a run of equally spaced
identical decorations, cut the carrier into equal periods, one
decoration per period. For example take each period from one
attachment site up to but excluding the next, extending the last
period by plain sites to the same length. There is room since
the attachments stop by $0.75H_j$, and the spacing is at most
$H_j/4$ for sufficiently large $R$. Make a period from a plain
bar and one previously built child. Make consecutive copies of
the period by doubling and binary expansion. Add the remaining
plain carrier pieces at the ends. All unions are connected.
Use the same procedure for the initial teeth and the final bare
extension, building each needed bar by doubling as well. The
absolute direction at each level can be fixed in advance, so
only translations are needed. This costs $O(\log(2m))$ entries
per level. With the matching first piece the clean joins alone
give $nm\exp(-O(\sqrt{\log m}))$ distinct answers.

For a different extreme, if $B$ consists of $d$ disjoint horizontal bars
specified by endpoints, use the row lists directly. For each bar
the difference simply extends each run of $A$ horizontally and
translates it, with coalescence. Sorting the resulting at most
$nd$ intervals by counting sorts yields $O(n+nd+k_{\rm last})$
time and space including output. Thus polylogarithmically many
bars permit listing within a polylogarithmic factor of input plus
output.

The intermediate counts can dwarf the final one. Take two
perpendicular bars of length $n=m=2q$, the first vertical.
Build $E_j=\{0,2,\ldots,2j-2\}$ on the horizontal axis by
adjoining single cells for $1\le j\le q$. Starting at $E_q$,
take successive unions with $E_j+1$, in increasing order of $j$.
The result is the full horizontal bar. Its difference against
the first bar is a rectangle with $4n$ outside neighbors.
Yet the intermediate $A-E_j$ have $nj$ runs each. Retaining
all their lists for the second phase takes cubic space. The
description is part of the input. Finding a good one is a
separate problem.

\paragraph{A test for output-sensitive algorithms.}
Even on pairs with only linearly many answers, near-linear listing
would give near-linear bounded monotone min-plus convolution. We
explain how the correspondence of Chan and Lewenstein
\cite[Corollaries~3.2--3.3 and Remark~3.4]{cl} for connected
monotone sets works when one sees only the \emph{outside}
neighbors, with no indication of which direction leads inside.

Take nondecreasing integer sequences $a_i,b_i$ in $[0,O(n)]$,
$0\le i<n$. Duplicate each last value at index $n$.
Let column $i$ of $A$ consist of all integer heights from $a_i$
through $a_{i+1}$ for $0\le i<n$, and form $B$ likewise from $b$.
These are connected and have $O(n)$ sites by telescoping.
Use $A,-B$ as the two inputs. Each column $k$ of $A+B$ is an
interval whose bottom is $\min_{i+j=k}(a_i+b_j)$ and whose top is
$\max_{i+j=k}(a_{i+1}+b_{j+1})$. Indeed consecutive contributions
$(i,j),(i+1,j-1)$ share height $a_{i+1}+b_j$.
Both endpoints are nondecreasing, since a pair can be stepped
back for the minimum and forward for the maximum.

Adjacent columns overlap by connectivity. Write $[L_k,U_k]$ for
the forbidden heights in column $0\le k\le 2n-2$. The reported
sites there form exactly the two integer intervals
\[
 [\min(L_k-1,L_{k-1}),L_k-1]\qquad\text{and}\qquad
 [U_k+1,\max(U_k+1,U_{k+1})],
\]
omitting absent neighbors from the minimum or maximum. Even
when $L_k=U_k$ there is a gap. Total variation bounds their
combined size by $O(n)$, and each of the two exterior columns also
costs $O(n)$. Counting sorts and one sweep recover the first
missing height above each lower run, precisely the desired minimum.
No witness indices are needed or recovered. This reduction gives
no unconditional time lower bound.

\section{Why three regular polygons are exceptional}
Fix a side count $q\ge3$. A piece consists of congruent regular
$q$-gons with disjoint interiors, connected by whole-edge contacts.
Scale the apothem to $1/2$. A pose is a proper motion of the second
piece relative to the first. Require disjoint tile interiors and at
least one new whole-edge contact. Allow other boundary contacts
unless specified. Poses count once regardless of the number of
witnessing contacts. A chain means a piece whose graph of whole-edge
contacts is a path. Isolated vertex contacts add no graph edges.

\begin{theorem}\label{thm:polygon}
Write $a,b$ for the piece sizes and $m=\min(a,b)$.
For $q=3,4,6$ the number of poses is
$O_q(ab\exp(-c\sqrt{\log m}))$.
For every other fixed $q$ the maximum is $\Theta_q(ab)$, even for
two chains and after identifying congruent unmarked unions.
The upper bound with the exponential saving holds for every $q$
if incidental partial overlaps of edges of positive length are
forbidden. It also holds for any family of poses whose translations
for each rotation are mutually separated by a fixed positive
distance, with constants depending on that distance.
\end{theorem}
\begin{proof}
A seam reverses the outward normal. Consequently the normals within
one piece belong to a rotated set of multiples of $\pi/q$, and
there are at most $2q$ possible relative rotations. A chosen pair
of edges fixes a proper pose, giving the elementary bound $q^2ab$.

For one rotation take spanning walks on the center segments across
whole seams. Such a segment lies in the interior of the union of
its two tiles, including at the seam midpoint. At a legal join the
walks therefore do not meet, since an open disk common to the two
unions cannot consist of their finitely many edges. But a joining
edge puts a pair of centers one unit apart. The translation lies
outside the difference of the walks and within distance one of it.
Theorem~\ref{thm:main} with budgets $2a,2b$ applies to any separated
family, using the smaller of one and the prescribed separation for
the mesh. For $q=3,4,6$ all center steps and joining steps, in the
common orientation determined by a join, belong to a single square
or triangular lattice. Thus translations for this rotation lie in
a translate of a fixed lattice.

If partial overlaps are forbidden, group by the first tile's outward
normal at one chosen joining seam. At the midpoint of a seam the
two tiles fill opposite half disks of a fixed positive radius.
Two sufficiently close placements in this group cannot differ by
a translation with nonzero normal component. In one order, applying
the difference to the moving tile pushes it into the fixed tile.
A nonzero tangential difference shorter than half a side creates a
partial overlap at the old seam. Thus the group is separated.

\paragraph{Chains with different pitches.}
Orient a tile $U$ with upper outward normal $(0,1)$, and let $V$ be
its half-turn. A step of length one along a normal to the current
tile, alternating $U,V$, creates a whole seam. At multiples $\theta$
of $2\pi/q$, put
\[
 v_\theta=(\sin\theta,\cos\theta),\qquad
 w_\theta=(-\sin\theta,\cos\theta).
\]
Starting with $U$ at the origin, a word $v_\theta,-w_\theta$
advances horizontally by $2\sin\theta$ and returns to height zero.

For even $q\ge8$ use two distinct such angles in
$[\pi/2,4\pi/5]$, one for each chain. For $q=8,10,12$ the pairs in
degrees are respectively $(90,135),(108,144),(90,120)$. For $q\ge14$
the interval contains two grid spacings. Repeat the two-step word.
Here $V=U$ as a tile, and $y=1/2$ supports each chain from above.
Nonconsecutive centers have horizontal distance at least
$2\sin(\pi/5)>\sec(\pi/q)$, the circumdiameter.

For odd $q\ge5$ set $\theta=2\pi j/q$ with $j$ nearest to $q/3$,
and $\phi=2\pi\lfloor q/4\rfloor/q$. Use the preceding two-step
word at $\theta$ and, for the other chain, the four-step word
\[
                 v_\theta,\ -w_\phi,\ v_\phi,\ -w_\theta .
\]
Its pitch is $2(\sin\theta+\sin\phi)$ and the heights are
$0,\cos\theta,\cos\theta-\cos\phi,\cos\theta,0$.
Here $\pi/2<\theta\le4\pi/5$ and $\pi/4<\phi<\pi/2$.
The $V$ centers lie at height
$\cos\theta\le-\sin(\pi/(2q))$, whereas their circumradius exceeds
$1/2$ by $\sin^2(\pi/(2q))/\cos(\pi/q)<\sin(\pi/(2q))$.
Again $y=1/2$ supports both chains.
For $q\ge7$ two steps give horizontal separation at least
$2\sin(\pi/5)>\sec(\pi/7)$. For pentagons any three steps, or two
including a $\phi$ step, exceed the circumdiameter horizontally.
Two successive $\theta$ steps give identically oriented tiles
separated horizontally by $2\sin(\pi/5)$. Project onto a signed
normal nearest horizontal. The projection distance
\[
 2\sin(\pi/5)\cos(\pi/10)=(1+\sec(\pi/5))/2
\]
is the width in that direction. Hence interiors do not overlap.
All these nonconsecutive distances exceed one, so the whole-seam
graph is a path. In the pentagon equality case the common
vertex of the first and third tiles is also a vertex of the
intervening tile. Counting all point contacts would therefore
create a cycle.

The two pitches have irrational ratio. The two sines used are
distinct, both in $(1/2,1]$. In the odd case the angles cannot be
supplementary since $q$ is odd. Suppose their ratio is $p/t$ in
lowest positive terms. The numbers $x,y$ given by $2i$ times the
respective sines are differences of $q$th roots of unity and satisfy
$tx=py$. By B\'ezout, $x/p=y/t$ is an algebraic integer in the
cyclotomic field. Each conjugate of $x$ or $y$ has modulus at most
two. For clarity, the ring generated over $\Z$ by a primitive
$q$th root of unity has an integral basis given by successive
powers below the degree of the cyclotomic polynomial, by monic
division. Multiplication by any nonzero member has a nonsingular
integer matrix in this basis. Its determinant is the product over
the conjugate embeddings, as one sees by evaluating at the distinct
primitive roots. Thus the absolute norm of
$x/p=y/t$ is at least one, so $p,t\le2$. This would give a ratio of
$1/2,1$ or $2$, all impossible. Adding one sine to the other in the
odd pitch preserves irrationality of the ratio.

Truncate to the specified sizes. A positive fraction of the tiles
in each chain start words at height zero. Turn the second chain by
a half-turn and translate it upward by one. Matching any two starts
by a horizontal slide gives a legal seam, with no overlap even
during straight approach from above. The slides are sums of the
indexed pitches and are distinct by irrationality.

Finally, only boundedly many linear parts of a congruence are
possible, since an exposed boundary segment must follow one of
finitely many edge directions. For each linear part and a given
target union, pull the target back by that linear part. The horizontal
difference between its leftmost highest point and its leftmost lowest
point is invariant under translation. The former comes exclusively
from the moving chain and the latter from the fixed one. Their
difference determines the slide uniquely. This also works after
filling holes and allowing reflections.
\end{proof}

The classification depends on resolution. In the construction the
slides occupy an interval of length $O_q(a+b)$ even when there are
order $ab$ distinct outcomes. Counting them at exact precision
therefore answers a different question from distinguishing them at
a fixed positive resolution.

\section{One seam at prescribed sizes}\label{sec:brushes}

The exceptional behavior in Theorem~\ref{thm:polygon} disappears
if two edges are not allowed to overlap partially. In fact the
order in its upper bound can already be attained when the two
pieces meet along just one closed side, with no extra point of
contact. Here the smaller piece can be arbitrarily small compared
with the other one.

\begin{theorem}\label{thm:brushes}
Fix $q\ge3$. For two whole-edge-connected pieces of exactly $a,b$
regular $q$-gons, $a\ge b\ge1$, forbid partial overlaps of edges of
positive length. With the other conventions of
Theorem~\ref{thm:polygon}, the maximum number of poses lies between
\[
 c_1 ab\exp(-C_2\sqrt{\log(2+b)})\quad\text{and}\quad
 C_1 ab\exp(-c_2\sqrt{\log(2+b)}),
\]
with positive constants depending only on $q$. The lower bound holds
even with all the following requirements simultaneously.
\begin{itemize}
\item The whole-edge graph of each input is a tree of degree at most
three. Within a piece isolated point contacts are allowed.
\item The intersection of the two closed pieces is one closed side.
\item A single relative rotation is used, with translations at any
prescribed fixed positive separation. The lower constant can depend
on that separation.
\item Congruent silhouettes count once, even after filling all
bounded complementary components and allowing reflections.
\end{itemize}
\end{theorem}

The upper bound was proved in Theorem~\ref{thm:polygon}. For the
lower bound we use the recursive brush idea of Asinowski et al.\
\cite[Theorem~4 and Lemmas~5--6]{brush}. A row carries widely spaced
smaller rows. Pick one child of each piece to interlock. Their
positions determine most of the translation. The two spacings
differ by just enough to keep \emph{every other} child pair apart,
while allowing the same ratio of lengths at every level. At the last
level two long teeth meet tip to tip. This last step controls the
entire intersection, including possible vertex contacts.

\subsection{A row and its branches}
For squares use horizontal unit rows with perpendicular branches.
For every other polygon put
\[
 \beta=\pi-\frac{2\pi}{q}\left\lfloor\frac q3+\frac12\right\rfloor,
 \qquad u=(1,0),\quad
 v=(-\cos\beta,\sin\beta),\quad w=(-\cos\beta,-\sin\beta).
\]
Here $\pi/5\le\beta\le3\pi/7$, as is seen by considering $q$ modulo
three. All three vectors are outward unit normals of a single tile.
Write $c=\cos(\beta/2)$, $e=(u-v)/(2c)$, $f=(u-w)/(2c)=R_\beta e$,
with $R_\beta$ the counterclockwise rotation.
Consider sites of kind $A$ centered at $i(u-v)+j(u-w)$, with the
orientation just chosen. At a site of kind $B$ add $u$ to this
center and negate the normals. The indices run over $\Z$.

\paragraph{Clearance in these coordinates.}
The only edge contacts of $A(i,j)$ are the intended full sides with
$B(i,j), B(i-1,j), B(i,j-1)$. For triangles this is the triangular
tiling. For $q\ge5$ a displacement between distinct sites of the
same kind has the form
\[
                 (\ell(1+\cos\beta),k\sin\beta),
            \qquad \ell\equiv k\pmod2 .
\]
For nonzero $\ell$ its length is at least $2c>\sec(\pi/q)$,
the circumdiameter. For zero $\ell$ use $2\sin\beta$, sufficient
for $q\ge6$. For pentagons at vertical distance $2\sin(\pi/5)$,
projection onto a signed normal nearest vertical gives exactly
the width $(1+\sec(\pi/5))/2$, as in the chain argument.
A vertex faces an edge and the intersection is a point.
Larger vertical distances give strict clearance. For different
kinds add $u$ to the displayed displacement. Apart from $u,v,w$
the lower bounds for the length when $\ell=0,-1$ or otherwise are
respectively
\[
        \sqrt{1+4\sin^2\beta},\qquad 3\sin\beta,\qquad
        1+2\cos\beta .
\]
All exceed $\sec(\pi/5)$. This proves disjointness of interiors
and excludes partial edge overlaps.

\paragraph{Slots.}
Henceforth measure distances in units of $c$, called slots.
Let $N$ be the positive unit normal to $e$ (a quarter-turn),
$N_f=R_\beta N$, and $\lambda=\tan(\beta/2)$.
For squares take $c=1,\ \beta=\pi/2,\ \lambda=0$, with $e$ horizontal
and $f$ vertical. In all cases the diameter of a tile is less than
three slots and $\sin\beta>1/2$.

From a virtual origin of kind $A$ list sites numbered $i=1,2,\ldots$
at
\[
                    i e+(i\bmod 2)\lambda N .
\]
These are the centers of a row, with odd sites of kind $B$.
In physical units the steps for nonsquares alternate $u,-v$.
At an odd site one may start a child row in direction $f$, using
that site as virtual origin. For nonsquares the first two steps
are $-w,u$, since $R_\beta u=-w$ and $R_\beta v=-u$. The rotated
normal set of kind $A$ is exactly that of kind $B$, also for odd
$q$. Thus a parent row and a plain child are in one common chart
with just the prescribed junction. The child can then use its own
rotated chart. A half-turn exchanges the two kinds, so reversing
a row of even length by a half-turn preserves its pattern of kinds.

\subsection{Two spacings}
Use a large even integer $R$, and set
\[
 H_j=100R^j\quad(0\le j\le k),\qquad
 r=\lfloor R/10^6\rfloor.
\]
Only $j\ge1$ denotes an actual level. Each of two families $X,Y$
has a row of $H_j$ sites at level $j$. Let $d_j$ be the first odd
integer at least $0.72H_j$.
\begin{itemize}
\item At level one, put a plain tooth of 40 sites on $X$ at $d_1$.
On $Y$ put such teeth at all $d_1+1000t\le0.75H_1$ with integer
$t\ge0$.
\item At level $j\ge2$ put $r$ children of level $j-1$ from the
same family at the sites $d_j+tp$, $0\le t<r$, using
\[
            p_X=10^4H_{j-1},\qquad
            p_Y=10^4H_{j-1}+1000H_{j-2}.
\]
\end{itemize}
All attachments are at odd sites between $0.72H_j$ and $0.75H_j$.
Each piece has at most $2H_j$ tiles by induction.

Here are useful bounds on \emph{centers}. In the row frame all
axial coordinates are in $[1,H_j]$ and transverse coordinates in
$[0,4H_{j-1}]$. At level one the transverse extent is below 44.
At higher levels the sharper upper bound is
\[
                  H_{j-1}\sin\beta+5H_{j-2}.
\]
Indeed a child point $(x,y)$ in its own frame at carrier index $d$
has parent coordinates
\[
       (d+x\cos\beta-y\sin\beta,\ \lambda+x\sin\beta+y\cos\beta).
\]
These formulas give the bounds inductively and place all decorations
strictly between $0.7H_j$ and $0.8H_j$ in axial projection.
In particular a decoration on a child clears the parent by more
than a diameter. Plain junctions have already been checked. Parallel
children have their lines at separation at least
$10^4H_{j-1}\sin\beta$ at levels $j\ge2$, and the corresponding
bound for the teeth is $1000\sin\beta$. Thus the indicated graphs
are trees of degree at most three and all these clearances persist
under plain continuations of the carrier row.

\subsection{The only contact}
Keep $X$ fixed and turn $Y$ by a half-turn. We claim that for an
absolute $c_0>0$ there are at least $c_0 R r^{2(j-1)}$ legal
displacements of the second virtual origin, separated by at least
one slot and giving exactly one common closed side. They have form
\[
      t e+z,\qquad 1.4H_j\le t\le1.6H_j,\quad |z|\le20H_{j-1}.
\]
All carrier sites stay strictly clear of the other piece, even
with plain continuations at either end.

At level one match the tooth on $X$ to any tooth on $Y$.
For carrier indices $d,m$ the displacement is
\[
                 (d+m)e+2\lambda N+81f+\lambda N_f .
\]
Indeed in a common column the two carriers are 81 steps apart.
The teeth occupy slots 1 through 40 and 41 through 80 respectively.
Their kinds agree with the column since the second traversal
is reversed and half-turned. The centers in slots 40 and 41 give
a whole seam. For $q\ge5$ two steps already advance $2c$ physical
units, more than a diameter. Squares are immediate. In the
triangular tiling a two-step pair touches only at an endpoint
of the intervening seam, and three steps advance more than a
diameter. Hence the intersection is exactly the closed seam.
The opposite carrier clears either tooth by at least
$41\sin\beta-6$ slots in transverse projection. The other teeth
on $Y$ miss the selected column by the spacing bound.
There are order $R$ choices, with displacement increments of
1000 slots. This proves the claim at level one.

For $j\ge2$ choose one child on each row and match these children
in their own frames by induction. If their carrier sites have
indices $d,m$, the displacement now has form
\[
                 (d+m)e+2\lambda N+t'f+z',
 \qquad 1.4H_{j-1}\le t'\le1.6H_{j-1},\quad |z'|\le20H_{j-2}.
\]
The bounds on $d,m$ give the claimed range at level $j$. The
transverse separation of the origins is at least
$1.4H_{j-1}\sin\beta-20H_{j-2}$. Subtracting the maximum
transverse extent of one piece and the width of a plain carrier
still leaves more than a diameter, for large $R$.

Distinct pairs of attachment indices have sums at least
$1000H_{j-2}$ apart. Indeed, for differences $s,t$ of the two
attachment numbers in $\{0,\ldots,r-1\}$, the difference divided by
$H_{j-2}$ is
\[
                       10^4R(s+t)+1000t .
\]
Use $s+t=0$ or $|s+t|\ge1$ and $|t|<r$.
Projecting perpendicular to $f$ removes the large displacement
$t'f$. For any unselected pair of children their lines are
therefore at distance at least
\[
                (1000\sin\beta-20)H_{j-2},
\]
more than both transverse extents together plus a diameter.
The same projection, with 40 in place of 20, separates
the displacement lists from different selections. Within one
list the child separation persists. We have multiplied the
number of choices by $r^2$ and introduced no new contacts.
This completes the induction.

\subsection{Exact padding and counting}
For sufficiently large $b$ choose
\[
 k=\lfloor\sqrt{\ln b}\rfloor,\qquad
 R=2\left\lfloor (b/800)^{1/k}/2\right\rfloor .
\]
Then $b/16\le H_k\le b/8$, since $k/R=o(1)$. Continue the
top row of $Y$ by bare sites to size $b$. On one continuous row
put
\[
                     T=\max(1,\lfloor a/(8b)\rfloor)
\]
copies of the $X$ pattern at start indices spaced by $4b$.
The spacing preserves phase. Including the intervening sites costs
at most $4b(T-1)+2TH_k\le a$ tiles. Continue this row plainly to
size $a$. Neither free end has a parity requirement. For a match
at a chosen copy the $Y$ projection lies within $2b$ of that
copy's start, by the displacement and axial bounds. Thus every
other decoration misses the guest. Displacements for different
copies are separated as well. Since $T\ge a/(16b)$ and
$r\ge R/(2\cdot10^6)$ for large $b$, the count is at least
\[
 c_0 T R r^{2(k-1)}
 \ \ge\ c_3(a/b)H_k^2 R^{-1}\exp(-C_3 k)
 \ \ge\ c_4 ab\exp(-C_4\sqrt{\log b}).
\]

For bounded $b$ and large $a$ use a plain carrier with 40-site
teeth at odd indices spaced by $1000(b+100)$. For example put
the teeth within the first half of a row of $a$ sites and remove
as many sites at the end as the teeth cost. Put all $b$ guest
sites in continuation of any one tooth. The same column check
gives a single closed seam and order $a$ placements. For the
finitely many remaining sizes split one row into consecutive
pieces. A larger fixed resolution always costs only a constant
factor, by greedily thinning the separated translations in the plane.

Finally the bottom support set lies entirely on $X$ and the top
one entirely on the translated $Y$, in the direction $N$. For
large $b$ this follows from the strict carrier clearance at the
top level, on both sides. For the bounded-$b$ tooth construction
the first guest site rises above the highest tooth center by
$\sin(3\beta/2)$ in physical units for nonsquares, greater than
the difference of any tile support radii. Successive advances
have positive height. Squares are immediate. No multiplicity
argument is needed for the remaining single placement.

Filling holes changes neither support set. The vector between
the leftmost points on these two supports determines the
translation, up to adding a fixed vector. Across both inputs
all edge directions belong to one fixed finite list, since
all rotations used are multiples of $\pi/q$. Sending an exposed
boundary segment to a segment of a target silhouette allows
only boundedly many linear parts, including reflections.
For each, pull the target back by that linear part and take the
support difference. At most one displacement remains.
This proves Theorem~\ref{thm:brushes}.\qed

\paragraph{Scope of verification.}
The \href{https://github.com/joshnunley/planar-path-boundaries/tree/v1.0.0}{Lean companion (v1.0.0)} treats the finite direction tree, a conditional
budget on that tree and the summation over four grids. The circle
test and the information loss per split are inputs. Separate lemmas
cover local boundary queries, spacing inequalities for the brushes,
the translated union identity and the charge for row starts. The
geometry, entropy inequalities, asymptotics and algorithmic bounds
remain written arguments. No numerical certificate is needed.

\paragraph{Acknowledgment and disclosure.}
AI assistants developed substantial parts of the proofs, text and
Lean source and provided independent critical readings. One such
reading supplied the example with two perpendicular bars in
Section~\ref{sec:reuse}. The results concern exact mathematical
placement. They make no assertions about assembly dynamics or
experimental systems.


\begin{thebibliography}{9}
\bibitem{brush} A. Asinowski, G. Barequet, G. Ben-Shachar, M. C. Osegueda and G. Rote.
On the number of compositions of two polycubes.
\emph{Computing in Geometry and Topology} 3(1) (2024), 4:1--18.
\href{https://doi.org/10.57717/cgt.v3i1.41}{doi:10.57717/cgt.v3i1.41}.
\bibitem{cl} T. M. Chan and M. Lewenstein.
Clustered integer 3SUM via additive combinatorics.
\href{https://arxiv.org/abs/1502.05204}{arXiv:1502.05204} (2015).
\bibitem{ct} T. M. Cover and J. A. Thomas.
\emph{Elements of Information Theory}, 2nd ed., Wiley, 2006.
\bibitem{pcfg} A. Winslow. Staged self-assembly and polyomino
context-free grammars.
\href{https://arxiv.org/abs/1304.7038v3}{arXiv:1304.7038v3}, 2013.
\end{thebibliography}
\end{document}